\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,xcolor}
\definecolor{accent}{HTML}{14625D}
\usepackage[unicode,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{accent}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{\thesubsection}{.6em}{}
\setlist{topsep=.25em,itemsep=.25em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\DeclareMathOperator{\tr}{tr}

\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\msc}[1]{\noindent{\small\textbf{Mathematics Subject Classification (2020).} #1.}\par\medskip}
\newcommand{\axiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\head}[2]{
\noindent{\small\color{accent}\textbf{PREPRINT}\hfill 15 December 2026}\par
\noindent\textcolor{accent}{\rule{\linewidth}{.7pt}}\par\medskip
{\noindent\LARGE\bfseries #1\par}\smallskip
{\noindent\textbf{Wentao Meng}, contributor\quad
\href{https://orcid.org/0009-0009-7776-1266}{\small ORCID 0009-0009-7776-1266}\par}
\medskip\noindent\textbf{Abstract.} #2\par\medskip}
\newcommand{\disclosure}{\section*{Disclosure}
OpenAI Codex was the principal tool for mathematical exploration and manuscript preparation. This text is primarily AI-generated. The contributor has checked and understood parts of the work. No independent peer review is claimed.}
\hypersetup{pdftitle={Sharp seventh-order stability of tangent projections for cubic graphs with two latent coordinates},pdfauthor={Wentao Meng (contributor)}}
\begin{document}
\head{Sharp seventh-order stability of tangent projections for cubic graphs with two latent coordinates}{Consider two orthogonal polynomial graphs with two latent coordinates, arbitrary ambient dimension, and bounded coefficients of degrees two and three. Let $r$ be the sum of the coefficient norms obtained by substituting each graph into the implicit equation of the other. We prove that the operator distance $\theta$ between the tangent projections at their designated centers satisfies $\theta^7\le C r$. A pair of ruled surfaces realizes this exponent. The argument combines polynomial near-inversion, an anisotropic change of scale, and a finite elimination over the rationals.}
\msc{14P99, 41A25, 68W30}

\section{The problem}
Orthogonally parametrized quadratic graphs occur in subspace-constrained matrix factorization \cite{zhai,shape}. One question is whether the tangent projection at the center of such a graph is determined by its image. We study a deterministic extension in which both quadratic and cubic normal terms are allowed. We work with polynomial residuals, with no sampling or noise assumptions.

Take $D\ge3$ and
\[
 g(t)=c+Ut+G(t),\qquad t\in\R^2,\qquad
 U^\top U=I_2,\quad U^\top G=0,
\]
where $G$ has only terms of degrees two and three, either degree possibly absent. Use $(\tilde c,W,\tilde G)$ for a second graph $\tilde g$. Define
\[
 F(z)=z-g(U^\top(z-c)),\qquad
 \tilde F(z)=z-\tilde g(W^\top(z-\tilde c)).
\]
The norm of a vector polynomial is the Euclidean norm of its vector of coefficients in the monomial basis. Write
\[
 r=\|\tilde F\circ g\|+\|F\circ\tilde g\|,\qquad
 \theta=\|UU^\top-WW^\top\|_{\op}.
\]
\begin{theorem}\label{main}
If the center norms and the coefficient norms of $G,\tilde G$ are at most $M$, then $\theta^7\le C_Mr$, with $C_M$ independent of $D$. No smaller positive exponent suffices in general, even for $D=3$.
\end{theorem}
The result allows flat directions, arbitrary relative positions of the centers and arbitrary output ranks. At $r=0$ it identifies the projection, even if a center can be moved. The proof uses a computer-assisted polynomial calculation in Lemma~\ref{alg}.

\section{Reduction to a near-inverse pair}
Put $A'(t)=W^\top(g(t)-\tilde c)$ and $B'(v)=U^\top(\tilde g(v)-c)$, using primes here as names, and write $D$ before a map for its differential. All polynomial error estimates below are coefficientwise. Constants depend only on $M$ except where indicated.
Since $\tilde F$ takes values normal to $W$ and $\|U^\top(I-WW^\top)\|_{\op}=\theta$, we have, with $\delta=\theta r$,
\[
 B'\circ A'=\id+O(\delta),\qquad A'\circ B'=\id+O(\delta).
\]
Let $h=B'(0)$ and $L_0=DA'(0)=W^\top U$. Along $t=zh$, the derivative of the first composition differs from $I$ by at most $C\delta(1+|z|^8)$ over the complex plane. Its determinant is nonzero for $|z|\le c_0\delta^{-1/8}$ when $\delta$ is small. In particular $f(z)=\det DA'(zh)$ has no root in this disk. Its degree is bounded by four. Factoring it as $f(0)\prod_j(1-z/z_j)$ gives $f(1)-f(0)=O(\delta^{1/8})$. For $\delta=0$ it is constant. Since $A'(h)=O(\delta)$ and $DB'(0)=L_0^\top$, the derivative at $h$ now yields
\[
 \theta^2\le 1-\det(L_0)^2\lesssim \delta^{1/8}.
\]
The first inequality follows by taking the two singular values of $L_0$, the smaller being $\sqrt{1-\theta^2}$.

A failure of the asserted bound would therefore give a sequence with $\theta\to0$, $\theta>0$ and
\[
 S=(L_0^\top L_0)^{-1}-I\succeq0,\quad
 \rho=\|S\|_{\op}=\theta^2/(1-\theta^2),\qquad \delta=o(\rho^4).
\]
Take $P=L_0^{-1}(A'-A'(0))$ and initially $Q(v)=B'(A'(0)+L_0v)$. Then $P$ has zero constant term and identity linear part. The coefficients up through degree three in $Q\circ P-\id$ allow us to change those of $Q$ by $O(\delta)$ so that, for a quadratic homogeneous $A$ and cubic homogeneous $K$,
\begin{equation}\label{pair}
 P=\id+A+C+K,\quad Q=\id-A+C-K,\qquad C=\tfrac12 DA\,A.
\end{equation}
The nonlinear coefficients of the original maps are $O(\theta)$ by orthogonality. Consequently those of $P,Q$ are $O(\theta)$ and $Q\circ P=\id+O(\delta)$. Differentiating $A'\circ B'$ at zero gives
\begin{equation}\label{dh}
 DP(h)=I+S+O(\delta).
\end{equation}

Write $L=DA(h)$. Then $DQ(P(th))[I+tL+t^2(S-L)]=I+O(\delta)$ as a polynomial of degree at most eight. As above, the determinant of the bracket has all roots outside a disk of radius $c_0\delta^{-1/8}$. Its constant coefficient is one. The coefficients of degrees two and four satisfy
\[
 \tr S-\tr L+\det L=o(\rho),\qquad \det(S-L)=o(\rho^2).
\]
Expansion of the second relation gives $\det L=O(\rho\theta)$ since $L=O(\theta)$. Thus
\begin{equation}\label{trace}
 \tr L=\tr S+o(\rho)\asymp\rho .
\end{equation}

For vector fields put $\mathcal B(E,G)=DE\,G+DG\,E$. Expansion in degrees four and five gives
\begin{align}
 \mathcal B(K,A)&=O(\delta),\qquad \Omega(A)-DK\,K=O(\delta),\label{eq}\\
 \Omega(A)&=DC\,C+\tfrac12D^2C[A,A]-D^2A[A,C].\notag
\end{align}
Indeed the fourth degree term in $Q\circ P$ is $-\mathcal B(K,A)$, and in degree five we average with $-P\circ Q(-\,\cdot)$ to keep the even part in $K$. The reverse composition has the same error order up to degree five since the coefficients of the formal inverse with identity linear part are fixed polynomials in the input coefficients up to that degree.

\section{Anisotropic rescaling}
Choose a unit vector maximizing $|\det(z,A(z))|$ on the unit circle as first axis, and choose the other axis so the second component there is $d_0\ge0$. Stationarity, also valid when the maximum vanishes, gives
\[
 A=(a_0x^2+b_0xy+c_0y^2,\ d_0x^2+a_0xy+f_0y^2).
\]
Define
\begin{align*}
 \lambda&=\max\{|a_0|,|b_0|,|c_0|,|f_0|,
 \sqrt{d_0|b_0|},\sqrt{d_0|f_0|},(d_0^2|c_0|)^{1/3}\},\\
 R&=\max(1,d_0/\lambda).
\end{align*}
By \eqref{trace}, $3a_0h_1+(b_0+2f_0)h_2\asymp\rho$, so $\lambda\gtrsim\rho$, and $\lambda R\lesssim\theta$. Conjugate $P,Q$ by $T=\operatorname{diag}(1,R)/\lambda$, replacing $P$ by $T^{-1}PT$ and likewise for $Q$. Reusing letters, write
\[
 A=(ax^2+bxy+cy^2,\ dx^2+axy+fy^2),\qquad
 (a,b,c,d,f)=\lambda^{-1}(a_0,b_0R,c_0R^2,d_0/R,f_0R).
\]
All are bounded by one in modulus, $\max(|a|,|b|,|c|,|f|)=1$, and $d=1$ if $R>1$. If $d\to0$, eventually $R=1$ and any limit field is nonzero and radial, $\ell(z)z$ for a linear form $\ell$, by the maximizing property. Write
\[
 K=(gx^3+ux^2y+ixy^2+jy^3,\ kx^3+lx^2y+mxy^2+ny^3).
\]
This field need not be bounded. The coefficient of $x^{q-v}y^v$ in component $1+w$ of the errors in \eqref{eq} and the original composition now satisfies
\begin{equation}\label{scale}
 O(\delta R^{v-w}/\lambda^{q-1}),\qquad q=4,5,\quad w=0,1.
\end{equation}

\subsection{A bound on the anisotropy}
We claim $R=O(\lambda/\rho)$. Otherwise pass to a subsequence with $R\rho/\lambda\to\infty$. Then $R\to\infty$, $d=1$, and all quartic errors through $y$-degree two are $o(1)$ since $\delta R^2/\lambda^3\lesssim\delta\rho/\lambda^5=o(1)$. Successively solving the two quartic equations at $y$-degrees zero, one and two gives diagonal factors $1,2,3$ for the next pair of cubic coefficients. In particular
\[
 u=-5ag-bk+o(1),\quad l=-4ak-2g+o(1),\quad
 \|K\|\lesssim1+|g|+|k|.
\]
The even quintic equations on the first axis give $3g^2+uk=O(1)$ and $3gk+lk=O(1)$, so $|g|\lesssim1+|k|$.

Put $\xi=\lambda h_1$. Since $(b_0+2f_0)h_2=O(\lambda/R)=o(\rho)$, we have $3a\xi=\tr S+o(\rho)$ and $|a\xi|\asymp\rho$. Set $w=h_2/(Rh_1)$. Then $w=o(|a|)$ by $\lambda/(R\rho)\to0$, and $\xi=o(|a|)$ by $\lambda^2/\rho=O(R^{-2})$. Equation \eqref{dh} becomes
\begin{equation}\label{srot}
 T^{-1}(S+O(\delta))T=\xi DA(1,w)+\xi^2D(C+K)(1,w).
\end{equation}
Divide by $\xi$. The lower left entry satisfies
\[
 O(\rho/(|\xi|R))=2+aw+3\xi k+O(|\xi|+|\xi|(1+|k|)|w|).
\]
Absorbing the term in $|\xi k||w|$ first bounds $\xi k$, then yields $\xi k\to-2/3$. As $|k|\to\infty$, the second quintic relation gives $g=4ak+o(1)$, $l=-12ak+o(1)$. The diagonal entries of \eqref{srot} now give
\[
 S_{11}/\xi=2a+3\xi g+o(|a|)=-6a+o(|a|),\qquad
 S_{22}/\xi=a+\xi l+o(|a|)=9a+o(|a|).
\]
This contradicts positive semidefiniteness and proves the claim.

\section{Bounded cubic fields}
With this bound on $R$, \eqref{scale} gives $o(\lambda)$ in every quartic slot and $o(1)$ in every quintic slot except possibly $y^5$ in the first component. Suppose $K$ stays bounded along a subsequence and pass to limiting coefficients.

If $d=0$, we have a nonzero radial $A(z)=\ell(z)z$ and no exceptional slot. The quartic equation becomes $4\ell K+\ell(K)z=0$. Applying $\ell$ shows $\ell(K)=0$, so $K=0$, whereas $\Omega(A)(z)=4\ell(z)^4z$, a contradiction. If $d>0$, conjugate once more by $(x,y)=(X,dY)$ so that $d=1$. The following calculation contradicts the nonzero normalized coefficients.

\begin{lemma}\label{alg}
For $d=1$ in the normalized quadratic field, suppose the fourth and fifth homogeneous terms of $Q\circ P-\id$ vanish except possibly $y^5$ in component one. Then $a=b=f=c=0$.
\end{lemma}
\begin{proof}
Write $P_3=C+K$ and $Q_3=C-K$. Use the full quintic term
\[
 DQ_3\,P_3+\tfrac12D^2Q_3[A,A]-D^2A[A,P_3].
\]
Solve both quartic components at $y$-degrees zero, one and two successively for $u,l,i,m,j,n$, dividing only by numerical constants. Conjugation by $(sX,s^2Y)$ leaves $d=1$ and scales $(a,b,f,c)$ with respective weights $(1,2,2,3)$. Over $\mathbb C$, the first nonzero one can therefore be set to one. For each of the four possibilities, the remaining equations generate the unit ideal over the rationals. The exact calculation is included in \texttt{anc/verify\_cubic.py} (Python with SymPy 1.14.0, symbol $h$ for $u$, $B$ for $K$). Each of the four Gr\"obner bases is $[1]$, excluding a common complex zero.
\end{proof}

\section{Unbounded cubic fields}
Suppose now $N=\|K\|\to\infty$. Pass to limits $K/N\to K_*$ and $A\to A_*$. From \eqref{eq},
\[
 \mathcal B(K_*,A_*)=0,\qquad DK_*\,K_*=\gamma y^5 e_1.
\]
We have $\gamma=0$. If the second component is nonzero, follow an integral curve with nonzero initial second velocity $c'$. Along it $y=y_0+c't$ and $x''=\gamma y^5$. If $\gamma\ne0$, then $x$ has degree seven in $t$, and all monomials of the second component along this path have distinct positive leading degrees, precluding a constant value $c'$. If the second component vanishes identically, $K_{*,1}\partial_x K_{*,1}$ is zero or has positive degree in $x$, yielding the same conclusion.

Nonzero velocities are thus constant on the straight lines they generate, first locally and then everywhere by polynomial identity. Nonparallel lines in the plane intersect, so all velocities are parallel. Homogeneity and invariance along this direction imply $K_*=v\ell^3$ with $\ell(v)=0$. Radial $A_*$ is excluded by the quartic equation, hence $d_*>0$. Rotating $v$ to the first axis and writing $L_*=(y^3,0)$, the equation $\mathcal B(L_*,A_*)=0$ gives
\begin{equation}\label{kernel}
 A_*=(-3fxy+cy^2,\ fy^2).
\end{equation}
Here $f\ne0$. Otherwise this would be a nonzero pure shear proportional to $v\ell^2$. In the old coordinates $d_*>0$ would force $\ell(e_1)\ne0$. The second component's $xy$ coefficient would be minus twice the first component's $x^2$ coefficient, whereas these are equal. Both would vanish, forcing $v$ parallel to $e_2$ and $\ell$ proportional to the first coordinate, contrary to normalization. Also $v$ cannot be parallel to the old $e_1$ since \eqref{kernel} would then imply $d_*=0$.

Choose converging rotations term by term making the first $xy^2$ coefficient of $K$ zero. This is possible by the implicit function theorem since at the limiting normalized shear the angular derivative of this coefficient is plus or minus three times the nonzero $y^3$ coefficient. In the new coordinates
\[
 K=jL_*+J,\qquad J=(gx^3+ux^2y,\ kx^3+lx^2y+mxy^2+ny^3),
 \quad |j|\asymp N,\quad\|J\|=o(|j|).
\]
The quintic exception is now an unknown multiple of $E_N=v_N\ell_N^5$ for unit $v_N,\ell_N$ with $|\ell_N(e_1)|\gtrsim1$ because the limiting shear direction differs from the original first axis. The map
\[
 \mathcal B(L_*,J)=
 \binom{3kx^3y^2+3(g+l)x^2y^3+(2u+3m)xy^4+3ny^5}
 {3kx^2y^3+2lxy^4+my^5}
\]
is injective on these six parameters and vanishes at $e_1$. It remains uniformly bounded below modulo $\R E_N$ by evaluating at $e_1$ to control the multiple first. Therefore $|j|\|J\|\lesssim1+\|J\|^2$ by \eqref{eq}, giving $\|J\|=O(1/|j|)$. Evaluating the same equation at $e_1$ and using $A_*(e_1)=0$ shows that the exceptional multiple tends to zero. Pass to $jJ\to J'$. We get
\begin{align}
 \mathcal B(L_*,J')&=\Omega(A_*),\label{lim5}\\
 A&=A_0+O(j^{-2})+o(\lambda/|j|),\quad
 A_0=(-3f_Nxy+c_Ny^2,\ f_Ny^2),\label{lim4}
\end{align}
where $A_0$ is the projection onto the kernel of $\mathcal B(L_*,\cdot)$ on quadratic fields. Equation \eqref{lim4} follows by dividing the quartic relation by $j$, so $f_N\to f$ and $c_N\to c$.

\subsection{The two remaining scales}
If $|j|=O(\lambda/\rho)$, then $|j|\lambda=O(1)$. Take a further subsequence with $j^2(A-A_0)\to\Delta$. Multiplying the quartic equation by $j$ gives
\[
 \mathcal B(L_*,\Delta)+\mathcal B(J',A_*)=0.
\]
Substitution in \eqref{kernel} gives $\Omega(A_*)=(cf^3y^5,4f^4y^5)$. Denoting the coefficients of $J'$ by $g,u,k,l,m,n$, equation \eqref{lim5} gives $k=l=g=0$, $m=4f^4$, $2u+3m=0$. Let $D'$ be the second $x^2$ coefficient of $\Delta$. The first $x^2y^2$ and second $xy^3$ coefficients of the last quartic equation give
\[
 3D'-8fu-3fm=0,\qquad 2D'+fm=0,
\]
inconsistent with $u=-3m/2$ and $fm\ne0$.

Otherwise pass to a subsequence with $|j|\rho/\lambda\to\infty$. The transformed $h=(x,y)$ has norm $O(\lambda)$. The matrix $M'=DA(x,y)+D(C+K)(x,y)$ is similar to $S+O(\delta)$, so $\tr M'=\tr S+O(\delta)$ and $\det M'\ge-O(\rho\delta)$. Now $\lambda/|j|=o(\rho)$, and \eqref{lim4} and $\tr DL_*=0$ imply
\[
 \tr M'=-f_N y+O(y^2)+O(\lambda/j^2+\lambda^2/|j|).
\]
Indeed $C(A_0)=(3f_N^2xy^2-c_N f_Ny^3/2,f_N^2y^3)$ has upper triangular differential. Hence $|y|\asymp\rho$ and
\[
 \begin{aligned}
 M'_{11}&=-3f_Ny+o(\rho), & M'_{22}&=2f_Ny+o(\rho),\\
 M'_{21}&=O(\lambda/j^2+\lambda^2/|j|), &
 M'_{12}&=O(\lambda+|j|\rho^2).
 \end{aligned}
\]
The off-diagonal product is $o(\rho^2)$ since $\lambda^2=O(\rho)$ and $\lambda/|j|=o(\rho)$. Thus $\det M'=-6f_N^2y^2+o(\rho^2)$, again impossible. This proves the upper bound.

\clearpage
\section{Matching ruled surfaces}
Set $P_0(z)=1+z+z^2/2$, $Q_0(z)=1-z+z^2/2$, so $P_0Q_0=1+z^4/4$. For small $s>0$ let $a=\sqrt{1-s^2}$, $\xi=s^2$, $W_0=(a,s)^\top$, $N_0=(-s,a)^\top$. Consider
\[
 (x,y,F_0(x,y)),\qquad (x,W_0u+N_0H_0(x,u)),
\]
where
\[
 F_0=\frac{a}{s}(P_0(\xi x)-1)y,\qquad
 H_0=\frac1s(a-Q_0(\xi x)/a)u .
\]
The first graph is centered at the origin, the second at $(x_0,0,0)$ where $Q_0(\xi x_0)=a^2$ and $x_0\to1$. In the corresponding translated coordinates both have bounded coefficients and zero nonlinear gradient at their centers. Matching $u=aP_0(\xi x)y$ gives a normal discrepancy $|(P_0(\xi x)Q_0(\xi x)-1)y|/s=O(s^7)$ on bounded sets. The matching map has a uniformly bounded inverse on such sets and both implicit maps are uniformly Lipschitz there. Norm equivalence for fixed-degree polynomials on a fixed ball therefore gives $r=O(s^7)$ in both directions. The projection gap is $s$. This proves sharpness.

\disclosure

\end{document}